\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{wine}{RGB}{111,36,43}
\definecolor{pine}{RGB}{18,94,69}
\definecolor{navy}{RGB}{28,65,114}
\usepackage[colorlinks,linkcolor=wine,citecolor=pine,urlcolor=navy,
  bookmarksnumbered,hypertexnames=false,pdftitle={Integral comparison of Artin leading terms at zero and one},
  pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Cp}{\mathbb C_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\old}{\mathrm{old}}
\newcommand{\reg}{\operatorname{Reg}}
\newcommand{\der}{\mathrm{R}}
\newcommand{\Art}{T\Omega}
\newcommand{\bdy}{\widehat\partial}
\newcommand{\eps}{\varepsilon}
\newcommand{\rr}{^{\mathrm r}}
\newcommand{\Eul}{\mathcal E}
\newcommand{\vb}[1]{\mathbf{#1}}
\newcommand{\rwed}{\bigwedge}
\newcommand{\tta}{\vartheta}
\newcommand{\atcbase}{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints}

\title{Integral comparison of Artin leading terms\\at zero and one}
\author{Kun He\thanks{Renmin University of China. \texttt{hekun2023@ruc.edu.cn}.}
\and Wenjie Jian\thanks{Beijing Institute of Technology. \texttt{1120233310@bit.edu.cn}.}}
\date{\vspace{-1.4em}}
\begin{document}
\maketitle

\begin{abstract}
Changing the sign on one Artin character can invalidate a leading term formula over an integral group ring.
We compare the signed bases for compact cohomology in OpenAI's December 2026 preprints with the two relative Euler characteristics of Breuning and Burns.
For every finite Galois extension of number fields this gives their leading term conjectures at zero and one, including the components at the prime two.
A cyclic quotient of order twice the coefficient prime detects the possible errors in sign, by varying the set of places at zero and isolating the trivial character at one.
The functional equation then gives the global epsilon constant conjecture and the three class group formulas of Chinburg.
At zero we also obtain the integral Rubin--Stark conjecture and its finite noncommutative version.
We compute the obstruction to prescribing all place differences in a free presentation and show why projection onto the selected split places suffices.
\end{abstract}

\section{Introduction}

The leading terms of the Artin $L$-functions of a Galois extension encode the
regulator of its units and the Galois structure of its ring of integers.
To recover integral information one has to compare all the leading terms
at once. Even the sign of the contribution from the trivial character can
matter. For example, on a cyclic group $A$ of order $2p$ the operation
that negates just this character is multiplication by
\begin{equation}\label{eq:reflection}
  1-2e_{\vb1}=1-\frac1p\sum_{g\in A}g .
\end{equation}
Each eigenvalue is a $p$-adic unit. The coefficient of every nonidentity
group element prevents this operation from being integral. We will use
this obstruction twice, with different sources for the sign.

Let $L/K$ be a finite Galois extension of number fields with group $G$.
We use the leading term classes $\Art(L/K,h)$ of Breuning and Burns
\cite[\S\S3--4]{BB07}. Their vanishing expresses an equality between
the extended boundary of an analytic leading term and a refined Euler
characteristic. At zero the latter is formed from Tate's canonical class
and the negative logarithmic regulator. At one it involves the global
fundamental class, local exponentials and the trace. We recall the
precise normalizations in \cref{sec:reduction,sec:zero,sec:one}.

\begin{theorem}[Integral leading terms]\label{thm:main}
For every finite Galois extension $L/K$ of number fields, with
$G=\Gal(L/K)$, one has
\[
  \Art(L/K,0)=\Art(L/K,1)=0
  \qquad\text{in } K_0(\Z[G],\R).
\]
\end{theorem}

These are Conjectures 4.1 and 3.3 of \cite{BB07}, respectively.
Wild ramification is allowed. We use as input the signed Artin value and
orientation theorems of OpenAI \cite[Theorems 1.1 and 1.2]{A}.
For the comparison at one we also apply the unit logarithm theorem
\cite[Theorem 1.2(i)]{Leop}. These results are from the December 2026
preprints. Our argument concerns the passage from their specific
comparisons to the two arithmetic classes.

\subsection{The comparison problem}

An orientation gives one integral basis for a regular coefficient,
with prescribed evaluations on all simple columns. A substantial part
of the passage to relative $K$-theory has already been made in
\cite[Theorems 75.1 and 76.1, Corollaries 75.2 and 76.2]{B}.
In particular, the regular twist occurs explicitly on page 374 there.
Equation (76.6) of that paper uses the real and finite trivializations
of its diagrams. Applying a relative formula to separately defined
arithmetic complexes requires identifying these trivializations, as
discussed also at the end of the proof of \cite[Proposition 73.4]{B}.
There is a specific difficulty at zero. Breuning and Burns
\cite[Remark 4.5]{BB07} point out that some signs in an earlier
comparison involving Artin--Verdier duality were unspecified.
The correction relating two definitions of refined Euler characteristic
in \cite[Theorem 6.2 and Remark 6.5]{BB05} is relevant even on a
two-term complex.

We start directly with the two bases in \cite{A}. This makes it possible
to compare with the Tate complex at zero and with the explicit
trivialization of \cite[(26)]{BB10}. The comparisons give different
restrictions on a possible change of basis. A single family of auxiliary
cyclic quotients detects the obstruction in both cases.

\paragraph{At zero.}
A place at which the Euler polynomial vanishes gives two cohomology
classes. In one degree the coordinate is a local constant, in the next
it is an unramified character. The ratio of their regulator coordinates
is exactly the logarithm of the residue cardinality of the base place.
After accounting for the other Euler factors we pass to the dual
complex. We compute with the negative of the old Euler characteristic.
This leaves room only for a simultaneous reversal on the whole
augmentation kernel of the places. Adding a prime inert in the cyclic
quotient changes the boundary of this reversal by the boundary of
\eqref{eq:reflection}. The leading term class is independent of that
addition.

\paragraph{At one.}
The real and finite maps compare two ordered bases of the same tangent
space. Once their common determinant is removed, the possible sign is
multiplicative in direct sums and depends only on the dimensions of
three spaces. Odd, nontrivial even and trivial characters of the cyclic
quotient separately realize the three dimensions. The abelian case over
$\Q$ of \cite[Corollary 1.3]{BB10} forces the last two signs to agree
by \eqref{eq:reflection}. The resulting signs on the original group
are determinants of a single signed group element. Complex conjugation
need not be central.

\paragraph{Consequences.}
The functional equation of \cite{BB07} gives the global equivariant
epsilon constant conjecture. Forgetting trivializations gives
$\Omega_1=0$ and $\Omega_2=\Omega_3=W_{L/K}$ in Chinburg's notation.
We give the deductions in \cref{sec:classes}. Only the zero comparison
is used in \cref{sec:rubin}, where we obtain Rubin's Conjectures B and
B$'$ and Conjecture 6.8 of Burns and Sano \cite{BS} for number fields.
In the latter case we need torsion-freeness only at the prime under
consideration. We give a direct determinant proof using a free quotient
of the place module. We also compute the cokernel of the stronger
prescription in \cite[Lemma 6.15(i)]{BS}. This isolates a problem with
that prescription even in a totally real $S_3$-extension of $\Q$.

\subsection{Related results}

Breuning and Burns \cite[Corollaries 1.3 and 1.4]{BB10} proved both
equalities for extensions with upper field abelian over $\Q$ and for a
family of quaternion extensions. For the three class group formulas
in the abelian-over-$\Q$ case see also \cite[Corollary 1.4]{BF}.
Johnston and Nickel \cite[\S\S4--5]{JN} treat further cases using the
structure of orders in group algebras.
Dasgupta, Kakde and Silliman \cite[Theorem 1]{DKS} prove an integral
minus-part theorem for abelian CM extensions of totally real fields,
including at two. The integral minus quotient at two requires separate
care. We make no comparison of its precision with projection from the
full group ring. For results on Stark units over complex cubic fields
see Zhang \cite[Theorems A--C]{Zhang}.
Wu and Peng \cite[Theorem~1.1, Corollary~1.2 and Theorem~13.1]{WP}
establish descent results for totally real dihedral and extraspecial
extensions. For a dihedral extension of degree eight with central
fixed field abelian over $\Q$, they obtain positive-rank
Rubin--Stark integrality for all three index-two subgroups.

The implications from an integral leading term formula have a long
history. We use the precise abelian implications of Burns, Kurihara and
Sano \cite{BKS}. The use of a free quotient and reduced exterior powers
is central to the work of Burns, Macias Castillo and Seo
\cite[Theorem 5.2 and Proposition 5.6]{W1},
\cite[Proposition 5.1, Theorems 5.5 and 6.1]{W2}.
Burns and Sano \cite[Remark 6.7]{BS} explain the relation with local
primitivity of the full zeta element. The more general congruences
studied by Burns, Puignau, Sano and Seo \cite[Conjecture 5.1]{BPSS}
are a separate question. The comparison in this paper precedes
these applications.

\section{Reduction to two comparisons}\label{sec:reduction}

\subsection{Relative classes and conventions}

For a finite group $G$ we write $K_0(\Z[G],\R)$ for the relative group
of $\Z[G]\to\R[G]$, and use the analogous convention locally. The class
of a triple $(M,f,N)$ uses an isomorphism from the scalar extension of
$M$ to that of $N$. In particular $(M,f,M)$ is the boundary of $f$.
We denote by $\bdy$ the extended boundary on the units of the real
centre, by $\#$ the involution induced by $g\mapsto g^{-1}$, and by
$\psi^*$ the duality involution on the relative group, as in
\cite[\S2.1]{BB07}. Thus $\psi^*\bdy(x)=-\bdy(x^\#)$.

For each prime $p$ put $R=\Z_p[G]$. Write $\partial$ for the boundary
on the units of the centre of $\Cp[G]$, using the inverse of the reduced
norm on $K_1(\Cp[G])$. With this convention a list of nonzero scalars
on the simple factors has zero boundary precisely when it is the reduced
norm of the image of \emph{one} element of $K_1(R)$. Indeed, this is
exactness at the middle term of
\[
 K_1(R)\longrightarrow K_1(\Cp[G])\longrightarrow K_0(R,\Cp).
\]
We use \cite[Lemmas 2.1 and 2.2]{BB07} in the form
\begin{equation}\label{eq:local}
 \bigcap_{p,j}\ker j_*=0,\qquad j_*\bdy(x)=\partial(jx),
 \qquad j_*:K_0(\Z[G],\R)\longrightarrow K_0(R,\Cp).
\end{equation}
In particular this test requires no assumption on the signs of leading
terms at quaternionic factors. We may use field isomorphisms $j:\C\simeq\Cp$ throughout.
In fact, for a fixed class and an embedding $\R\hookrightarrow\Cp$,
choose a presentation by finitely many triples. The subfield generated by
their matrix entries is countable. Extend the given map on that field to
the algebraic closures and then use transcendence bases of the same
cardinality to obtain an isomorphism with the same effect on the class.
Duality commutes with these scalar extensions.

Write $S$ for a finite set of places of the base field containing the
archimedean and ramified places. For the comparisons we take $S$ large
enough that $\Pic(\OO_{L,S})=0$ and include all places over $2p$.
We can kill the class group by adding the supports of ideals representing
generators. These enlargements are allowed by \cite[Proposition 3.4
and the discussion following Conjecture 4.1]{BB07}.
We write $S_L$ for the places of $L$ over $S$ and put
\[
 U_S=\OO_{L,S}^{\times},\quad Y_S=\Z[S_L],\quad
 X_S=\ker\bigl(Y_S\xrightarrow{\mathrm{sum}}\Z\bigr),\qquad
 \lambda_S(u)=-\sum_{w\in S_L}\log|u|_w\,w .
\]
The complex absolute value is squared and $|\pi_w|_w=(\mathrm Nw)^{-1}$
for a finite uniformizer. Write $L_S(\chi,s)$ for the Artin function
using arithmetic Frobenius with the factors in $S$ omitted.
A star denotes the first nonzero Laurent coefficient in $s-h$, also
for a pole. Thus $\zeta_S^*(h)_\chi=L_S^*(\chi,h)$ and $\#$
interchanges $\chi$ and $\chi^\vee$.

For a perfect complex $C$ with a trivialization $t$ from even to odd
cohomology over the scalar field put
\begin{equation}\label{eq:old}
 \Eul(C,t)=-\chi^{\old}(C,t^{-1}).
\end{equation}
In a projective model this is the triple from the sum of the even terms
to the sum of the odd terms. After splitting the cycles and boundaries,
it acts by $t$ on cohomology and matches the two copies of each boundary
using the differential or its inverse \cite[\S6]{BB05}. In the notation
of \cite[\S\S3--4]{BB07} our two classes satisfy
\begin{align}
 \psi^*\Art(L/K,0)&=\bdy(\zeta_S^*(0)^\#)-\Eul(\Psi_S,\lambda_S),
       \label{eq:Tzero}\\
 \Art(L/K,1)&=\bdy(\zeta_S^*(1))+\chi_G(E_S(\mathcal L),\mu_L).
       \label{eq:Tone}
\end{align}
Here $\Psi_S$ is the unit complex with cohomology $U_S,X_S$ in
degrees $0,1$. The first identity is precisely \cite[Remark 4.3]{BB07}.
For example, on the same complex the correction from $\chi_G$
to $\Eul$ is the boundary of minus identity on its real $H^1$
\cite[Theorem 6.2 and Remark 6.4]{BB05}. In \cite[Remark 4.3]{BB07}
the opposite extension class in the injective resolution convention
provides exactly this correction.
The second uses the complex and trivialization of \cite[\S3.1]{BB07}
for the exponential lattices $\mathcal L$. We will use its compact
description from \cite[\S5]{BB10}.

\subsection{Two tests on one cyclic quotient}

Fix $p$. Choose an imaginary cyclic extension $E/\Q$ of degree $2p$.
For $p=2$ take $\Q(\zeta_5)$. For odd $p$ take the compositum of
$\Q(i)$ with the degree $p$ subfield of $\Q(\zeta_{p^2})$. The latter
is real since conjugation has order dividing two in a quotient of odd
order. Thus $A=\Gal(E/\Q)$ is cyclic and complex conjugation has
nontrivial image $\bar c$ in it.

Let $F/\Q$ be any finite Galois extension containing $E$. In the next
two sections $G=\Gal(F/\Q)$, $c$ is complex conjugation for a chosen
embedding and all the above notation refers to $F/\Q$.
For a representation $W$ of $G$ with character $\chi$ define
\begin{equation}\label{eq:dims}
 b(W)=\dim W^{c=-1},\qquad
 u(W)=\dim W^{c=1}-\dim W^G,\qquad a(W)=\dim W^G .
\end{equation}
We state the exact outputs required of the two comparisons.

\begin{proposition}[Comparison at zero]\label{prop:zero}
For each allowed large $S$,
\[
 j_*\psi^*\Art(F/\Q,0)\in\{0,\Delta_S\},\qquad
 \Delta_S=\partial[-\id\mid\Cp\otimes X_S].
\]
Here and below the boundary of an automorphism means the boundary of
its reduced norm.
\end{proposition}

\begin{proposition}[Comparison at one]\label{prop:one}
There are signs $s_-,s_+,s_0$ independent of the irreducible character
$\chi$ such that
\[
 j_*\Art(F/\Q,1)=\partial(s),\qquad
 s_{\chi^\vee}=s_-^{b(W)}s_+^{u(W)}s_0^{a(W)} .
\]
\end{proposition}

\begin{proof}[Proof of \cref{thm:main} from \cref{prop:zero,prop:one}]
At zero choose $v\notin S$ inert in $E$, by Chebotarev
\cite[Chapter V, Theorem 3.23]{CFT}, and put $S'=S\cup\{v\}$.
If the class in \cref{prop:zero} is nonzero, independence of $S$
gives $\Delta_S=\Delta_{S'}$. Projection onto the new coordinates
gives an exact sequence
\[
 0\longrightarrow X_S\longrightarrow X_{S'}
 \longrightarrow Y_{\{v\}}\longrightarrow 0.
\]
Indeed one can adjust the augmentation using a place over $S$.
The difference of the boundaries is therefore the boundary of minus
identity on the last module. Under the quotient $G\to A$ this becomes
minus identity on a single trivial line. To see this, take the orbit
sums for $\Gal(F/E)$ on the primes above $v$. There is just one orbit.
The quotient map on the relative group is induced by taking
$\Gal(F/E)$-invariants on projectives \cite[\S2.1.3]{BB07}.
Over the split field this keeps the simple factors inflated from
$A$. The quotient of the boundary is thus the boundary of
\eqref{eq:reflection}. This boundary is nonzero, since the determinant
of any invertible matrix over the commutative ring $\Z_p[A]$ belongs
to $\Z_p[A]^\times$. This proves vanishing at zero. No consistency
between the two choices in \cref{prop:zero} was assumed.

At one, project to $A$ and apply \cite[Proposition 3.5]{BB07} and
\cite[Corollary 1.3]{BB10}. The boundary there is zero. On the
characters of $A$, take the element $s_+$ if $s_-=s_+$ and $s_+\bar c$
otherwise. Its values agree with the proposed signs except possibly at
the trivial character. Disagreement there would make their quotient
\eqref{eq:reflection}, again impossible. Hence $s_0=s_+$. On $G$ itself
the signs are now the determinants of $s_+$ or $s_+c$, respectively,
since $\det(c\mid W)=(-1)^{b(W)}$. Both are units of $R$.

Finally, for the original extension $L/K$, take $F$ to be the compositum
of a normal closure of $L/\Q$ with $E$. Restrict from $\Gal(F/\Q)$
to $\Gal(F/K)$ and then take the quotient by $\Gal(F/L)$.
Both operations commute with scalar extension. By
\cite[Proposition 3.5 and Remark 4.2]{BB07} the resulting classes are
those for $L/K$. Since $\psi^*$ is an involution we obtain both
vanishings at $p,j$. Now use \eqref{eq:local}. The field $F$ can vary
with $p$.
\end{proof}

\subsection{The integral input to both propositions}\label{sec:reg}

Keep $F/\Q$ as above, $S_f=S\setminus\{\infty\}$ and $h=0,1$.
Let $\kappa_p$ be the cyclotomic character and use $R(h)$ as a right
$R$-module. The absolute Galois group acts on the left by
$\gamma x=\kappa_p(\gamma)^h\bar\gamma x$, where $\bar\gamma\in G$.
Set
\[
 K_h=\operatorname{fib}\left(
 C^\bullet(\Gamma_{\Q,S},R(h))\xrightarrow{\mathrm{res}}
 \bigoplus_{v\in S} C^\bullet(\Gamma_v,R(h))\right),
 \qquad P_h=K_h[1].
\]
Use one algebraic closure with the local embeddings and the conjugating
maps of \cite[Theorem 7.3]{V}. Here $\Gamma_{\Q,S}$ is the absolute
Galois group modulo inertia outside $S$, $\Gamma_v$ is a local
absolute Galois group,
and we use ordinary cochains also at infinity. The differential of
the fibre is $(x,t)\mapsto(dx,\mathrm{res}\,x-dt)$. Thus local
cochains enter $P_h$ by $t\mapsto(0,t)$ with positive sign.
Theorems 6.1 and 7.3 of \cite{V} give a perfect model of $P_h$
in degrees $0,1,2$ of class zero and an integral Shapiro comparison
\begin{equation}\label{eq:shapiro}
 K_h\simeq \der\Gamma_c(\OO_{F,S},\Z_p(h))\rr .
\end{equation}
For a left module $M$, the notation $M\rr$ means $m\cdot g=g^{-1}m$.
To see the actions in \eqref{eq:shapiro}, use the finite étale
pushforward modulo $p^n$ along the cover of rings of $S$-integers.
Label the delta functions on the sheets by $[x]$, $x\in G$.
Galois transport acts by left translation. Pullback by the field
automorphism $g$ sends $[x]$ to $[xg^{-1}]$. Use the projection formula
for the Tate twist, both globally and on each local orbit. The
comparison of étale and Galois cochains on these finite sheaves follows
from \cite[II, Proposition 2.9]{ADT}, since $p$ is inverted.
Taking fibres and derived inverse limits gives the asserted equivariant
identification. At infinity each pair of conjugate sheets has trivial
stabilizer, so that even at two its contribution over $F$ is one copy
in degree zero before insertion.

We write $[M]$ for the determinant of a projective module in the virtual
category and $[C]$ for the ordered determinant of a perfect complex.
A basis means an isomorphism from the unit object to this determinant.
We follow \cite[\S6.1]{V}. Terms occur in increasing degree, odd
terms are inverted, and inversion reverses products. Over a field
interchange of dimensions $m,n$ contributes $(-1)^{mn}$. We write
$[\vb x]$ for the volume of an ordered basis. In degrees $0,1$ the
pair $M\xrightarrow{d}M$ has an identity volume $[\vb x][\vb x]^{-1}$
for every $d$. Its acyclic contraction, when defined, is $\det d$.
Evaluation in the opposite order contributes $(-1)^{\dim M}$.

\begin{lemma}[Regular coefficient]\label{lem:orientation}
There is a basis $\omega_h$ of $[P_h]$ over $R$ whose image under
$-\otimes_R W$ for each simple left column $W$ of character $\chi$ is
\begin{equation}\label{eq:orientation}
 \omega_{h,W}=jL^*(\chi^\vee,h)\,
      \rho_{p,S}\bigl(j\rho_\infty^{-1}(1)\bigr).
\end{equation}
Here $L$ retains every finite Euler factor. The maps $\rho_\infty$
and $\rho_{p,S}$ are the evaluations of \cite[Definitions 2.3 and 3.1]{A}
on $W$ at $h$, transported to the chosen component.
\end{lemma}
\begin{proof}
Realize $W$ over a splitting number field and use $j$ to select a place
above $p$. Take the orientation of \cite[Theorem 1.2]{A} on $R(h)$,
using \cite[Propositions 11.4 and 11.5]{V}. This is allowed since
$R(h)$ is free on the right and is unramified outside $S$.
A stable lattice in $W$ is free over the local coefficient integers.
The change of coefficients of \cite[Theorem 6.1]{V} requires projectivity
on this target side. It takes $R(h)$ to the lattice with twist $h$.
Theorem 1.1 and (1.2) of \cite{A} now give the formula, since geometric
Frobenius on $W$ gives the arithmetic Euler polynomial of $W^\vee$.
For inertia invariants this follows by averaging over the finite inertia
image in characteristic zero. The basis was chosen before this scalar
extension. In particular the same choice works for every simple
column, even if distinct columns reduce to overlapping constituents
modulo $p$.
\end{proof}

Two different multiplicity spaces occur below. In characteristic zero
we have, functorially,
\begin{align}
 M\rr\otimes_G W &\simeq (M\otimes W)^G
            \simeq\Hom_G(W^\vee,M),\label{eq:direct}\\
 (M^\vee)\rr\otimes_G W &\simeq \Hom_G(W,M)^\vee,\qquad
 f\otimes z\longmapsto\bigl(u\mapsto f(u(z))\bigr).\label{eq:dual}
\end{align}
Here $\otimes_G$ means tensor product over the split group algebra.
The first isomorphism in \eqref{eq:direct} can be given by the sum
over $G$. The actual maps on the trace terms will be specified
separately. The second line uses the contragredient left action before
passage to the right. It is perfect by semisimplicity. Thus the same
scalar in \eqref{eq:orientation} occurs in the $\chi$-coordinate of
the dual complex at zero and in the $\chi^\vee$-coordinate of the
original complex at one. This accounts for the different involutions
in \eqref{eq:Tzero} and \eqref{eq:Tone}.

\section{The comparison at zero}\label{sec:zero}

We first compute a scalar on each column of $P_0$ in coordinates
fixed by local insertion and cup product. We then identify the integral
complex used in \eqref{eq:Tzero} and compute the effect of duality on
that scalar. Only the second step involves the convention for the last
map of a distinguished triangle.

\subsection{Compact cohomology and the two local coordinates}

In the rest of this section scalar extensions in cohomology and in
$\Hom_G$ are implicit. The dual of a vector space is denoted by
$(-)^\vee$. Put
\[
 X(W)=\Hom_G(W,X_S),\quad U(W)=\Hom_G(W,U_S),\quad
 U_0(W)=\Hom_G(W,\OO_F^\times).
\]
The two nonzero possible cohomology groups of $P_0\otimes_R W$ over
$\Cp$, in degrees zero and one, are
\begin{equation}\label{eq:compact0}
                X(W)^\vee,\qquad U(W)^\vee .
\end{equation}
Indeed, before taking the column, local constants modulo the diagonal
give the first group. A global additive character locally zero at $S$
factors through a finite unramified class group and vanishes.
For the second group take the compact argument first in cup product
against positive Kummer classes and take the compact trace.
At finite level these are the pairings of \cite[Lemma 6.2]{V}.
The Kummer sequence and finiteness of the class group give the unit
dual on inverting $p$, and the dual of the $p$-power roots of unity
disappears in degree three of $K_0$. See also
\cite[Lemma 73.8, (73.10)]{A}. Applying \eqref{eq:dual} gives
\eqref{eq:compact0}.

For clarity, the map on the unit dual in this argument has no factor
of $|G|$. The coefficient map $[g]\mapsto gz$ for $z\in W$ has dual
$\xi\mapsto(\xi(gz))_g$. Its component on the identity sheet is
$\xi(z)$. Pairing on induced modules is the sum of the products on
matching sheets. Under Shapiro this is corestriction, and
$\inv_v\circ\mathrm{cor}_{w/v}=\inv_w$.
Consequently the adjoint of taking the column acts on a Kummer class
$u$ by $u\mapsto u(z)$, giving exactly \eqref{eq:dual}. This uses
the trace compatibility of \cite[Proposition 2.4, pp.~16--17]{A}.

For a chosen $w\mid v$ let $D_v,I_v$ be the decomposition and inertia
subgroups. At a finite $v$ write $e_v,f_v$ for the ramification index
and residue degree, $q_v=\mathrm Nv$. At infinity use the chosen complex
embedding $\sigma$. Put
\[
 I=W^G,\qquad B=W^{c=1},\qquad H=\bigoplus_{v\in S_f} W^{D_v}.
\]
Write $i_S:I\to H\oplus B$ for the diagonal and $i_\infty$ for its
last component. Local constants give $X(W)^\vee=(H\oplus B)/i_S I$.

\begin{lemma}[Local rows]\label{lem:rows}
On the row of a constant $z\in W^{D_v}$ the transpose of
$\lambda_S:U(W)\to X(W)$ has value on $u\in U(W)$ equal to
\[
 \begin{cases}
   -\log|\sigma(u(z))|,&v=\infty,\\[2pt]
   (\log q_v)\,e_v^{-1}\ord_w(u(z)),&v\in S_f .
 \end{cases}
\]
Logarithms and valuations here are extended linearly from the units.
At a finite place the positive degree-one insertion of the unramified
class of parameter $z$ gives $e_v^{-1}\ord_w(u(z))$.
\end{lemma}

\begin{proof}
On the chosen orbit the invariant $\sum_{g\in D_v}[g]$ corresponds
to the constant one at $w$. Its image on $z$ is $|D_v|z$. Thus in
\eqref{eq:dual} the specified constant is represented by
$|D_v|^{-1}w^\vee\otimes z$, where $w^\vee$ extracts the coefficient
at $w$. This division takes place only after scalar extension.
At infinity $|D_v|=2$ cancels the exponent two of the complex
absolute value. At a finite place $\log\mathrm Nw=f_v\log q_v$
and $|D_v|=e_v f_v$.

For degree one, the unramified character taking arithmetic Frobenius
to one restricts to $f_v$ times the character with that normalization
over $F_w$. More explicitly, on the orbit of the identity sheet the
class with coefficients in $R$ obtained by multiplying this character
by $\sum_{g\in D_v}[g]$ has Shapiro coordinate $f_v$ at $w$ and zero
on the other orbits. Taking its image on $z$ and dividing by $|D_v|$
therefore gives the asserted row by the compact-first identity
$\inv_w(\mathrm{unr}_w\smile\delta x)=\ord_w(x)$
of \cite[(2.10), Proposition 2.4]{A}.
At $v=p$ the negative connecting map in \cite[(2.8)]{A} gives
the same parameter. On a trivial summand, if $(1-\varphi)x=1$,
its value on arithmetic Frobenius is $x-\varphi x=1$.
After restriction to $F_w$ the cokernel coordinate is the trace
from the maximal unramified subfield, so the value is again $f_v$.
\end{proof}

\subsection{The leading coefficient in the compact basis}

Let $\tta_{\lambda_S^t}$ be contraction of the determinant in
\eqref{eq:compact0} by the transpose of $\lambda_S$ on the indicated
multiplicity spaces. We use $j$ on the regulator entries.

\begin{lemma}\label{lem:readzero}
For every simple column of character $\chi$,
\[
           \tta_{\lambda_S^t}(\omega_{0,W})=jL_S^*(\chi^\vee,0).
\]
\end{lemma}
\begin{proof}
Let $\phi_v$ be geometric Frobenius on inertia invariants and write
\[
  d_v=\det(1-\phi_v\mid W^{I_v}/W^{D_v}),\qquad
  t_v=\dim W^{D_v}.
\]
The local identity volume on the complement of the fixed space
contracts to $d_v$ by \cite[Proposition 2.2]{A}, including at $p$.
Indeed Frobenius has finite order on the Artin factor and the local
base field is $\Q_p$ at $p$. Thus the quotient there has no eigenvalue
one. The fixed pair has zero differential and we retain the same basis
in both degrees.

By the divisor sequence up to the finite class group, the rows
$e_v^{-1}\ord_w$ identify the quotient $U(W)/U_0(W)$ with $H^\vee$.
To see surjectivity, apply $\Hom_G(W,-)$ to the rational divisor
sequence and identify the homomorphisms to each permutation module
by evaluation at $w$. The unscaled rows then give
$\bigoplus_{v\in S_f}(W^\vee)^{D_v}$, and each $e_v$ is nonzero.
Choose lifts of the basis dual to a basis $\vb h$ of $H$ using the
scaled rows.

Put $i=\dim I$, $b_0=\dim B$, $t=\dim H$ and $u=\dim U_0(W)=b_0-i$.
Take bases $\vb a,\vb u$ of $I,U_0(W)$ and complete $i_\infty\vb a$
to $(i_\infty\vb a,\vb b)$ in $B$. On the line of \cite[(2.3)]{A}
use the volume
\[
  \beta=[\vb a]^{-1}[i_\infty\vb a,\vb b][\vb u^\vee]^{-1}.
\]
Its real evaluation is the determinant of the negative logarithmic
rows on the ordinary units by \cite[(2.6)--(2.7)]{A}.

We give the finite sign calculation. In the notation of
\cite[proof of Proposition 2.2, p.~14]{A}, the filled complex $C$
is the fibre of $\mathrm{res}-j_{\loc}$ on global cochains plus the
local conditions $\mathcal F$. With $\pi:C\to\mathcal F$ the projection,
the model $\mathcal F\oplus C[1]$ has differential
$(f,x)\mapsto(df-\pi x,-d_Cx)$. For $x=(u',f',t')$ in global,
condition and local coordinates, the map to $P_0$ is
$(f,x)\mapsto(u',t'+j_{\loc}f)$, with contractible kernel.
This explains both positive insertion and negative projection.
Over a field we can split off the
acyclic terms and replace $C$ by its cohomology in this construction.
Indeed a change of the splitting by a homotopy gives a triangular
change with identity diagonal in the cone. Equivalently one can use
the compatibility with cohomology of \cite[Theorem 3.3]{BB05}.
The remaining complex in degrees $-1,0,1$ is
\[
       I\xrightarrow{-i_S}H\oplus B\xrightarrow{0}H\oplus U_0(W)^\vee.
\]
The first $H$ consists of local constants, the second of the
degree-one insertions of \cref{lem:rows}. The final quotient is
identified by pairing with ordinary units.

Starting with $[\vb h][\vb h]^{-1}\beta$, reordering by degree
with reversed inverse products costs $t(b_0+u)$ in the sign exponent.
Indeed the two $H$ factors together pass $\vb a$, and the inverse
one passes $B$ and the inverse unit factor. Changing the middle basis
to $(-i_S\vb a,\vb h,\vb b)$ costs $i+it$. Evaluation of the initial
inverse-first pair costs another $i$. The sum is even. The volume on
cohomology, apart from the $d_v$, is therefore
\[
           [\vb h,\vb b][\vb h,\vb u^\vee]^{-1}.
\]
By \cref{lem:rows} the finite rows vanish on ordinary units and their
matrix on the chosen lifts is diagonal with entries $\log q_v$.
Consequently
\[
 \tta_{\lambda_S^t}(\rho_{p,S}(j\beta))
   =j\left(\rho_\infty(\beta)\prod_{v\in S_f} d_v(\log q_v)^{t_v}\right).
\]
Each local multiplier is the leading coefficient at zero of
$\det(1-q_v^{-s}\phi_v\mid W^{I_v})$. Substitution in
\eqref{eq:orientation} proves the lemma.
\end{proof}

\subsection{The integral dual and the unit coordinate}

Recall that $K_0$ as the argument of a derived functor denotes the compact complex of twist zero. Set
\[
            C_p^0=\der\Hom_{\Z_p}(K_0,\Z_p)[-2],
\]
with left action $(gf)(x)=f(xg)$. We need more than an abstract
identification of its cohomology modules. A change of just the unit
coordinate, for instance, acts on a column of multiplicity $r$ by
the $r$-th power of the change.

\begin{lemma}\label{lem:coordinates}
There is an integral identification $C_p^0\simeq\Z_p\otimes\Psi_S$.
In the coordinates dual to \eqref{eq:compact0}, the trivialization
transported from $\lambda_S$ is $\epsilon_S\lambda_S$ for a single
$\epsilon_S\in\{1,-1\}$ on the entire module.
\end{lemma}

\begin{proof}
Write $D=\der\Gamma_c(\OO_{F,S},\Z)$ with the ordinary local terms,
and put $V=\Hom_\Z(U_S,\Q)$. In the construction of
\cite[Propositions 2.5 and 3.5]{Bu}, the perfected complex is
\[
    D^{\rm perf}=\Cone\bigl(V[-3]\xrightarrow{\theta}D\bigr),
       \qquad H^3(\theta)(\ell)=\ell\bmod\Z
                   \ \text{in }\Hom(U_S,\Q/\Z).
\]
Here $\ell\bmod\Z$ is evaluated by cup product with the unit and
the trace in $H_c^3(\mathbf G_m)$. This is the Artin--Verdier
identification used in \cite[\S3.3]{Bu} and
\cite[(34)--(36), (64)--(66)]{BF98}. In the latter convention the
unit occurs first, but its degree is zero so that this interchange
has sign one.
The map from $D$ induces an isomorphism after derived reduction
modulo $N=p^m$ because multiplication by $N$ on $V$ is bijective.
These maps are compatible for varying $m$. By perfection and
\eqref{eq:shapiro} their limit gives $D^{\rm perf}\otimes\Z_p\simeq K_0$
with the action converted as in \eqref{eq:shapiro}. Dualizing and using
\cite[Proposition 3.5(e)]{Bu} gives the claimed identification.
Part (e) induces the identity on the unit and place coordinates of
part (c). We compare those coordinates with the compact ones.

The coordinate in degree one of $D^{\rm perf}$ comes directly from
$D$, by insertion of local constants modulo the diagonal. In degree
two the map to $V$ has image $\Hom(U_S,\Z)$ and zero kernel because
$\Pic(\OO_{F,S})=0$. We calculate its reduction using the cone with
positive projection onto the shifted source. For
$\ell\in\Hom(U_S,\Z)$ pull $\theta$ back along
$1\mapsto\ell/N$ from $\Z[-3]$, forgetting the action for this
calculation on an individual element. Represent the resulting map by
a cocycle $y$ of degree three. Thus $[y](u)=\ell(u)/N\bmod\Z$.
Choose $x$ with $dx=-Ny$. Explicitly the small cone has differential
$(x',m)\mapsto(dx'+my,0)$ on its degree-two term.
It has cocycle $(x,N)$
mapping to $\ell$. Its reduction corresponds in
$\Cone(N:D\to D)$ to $(x,y)$. Indeed in the multiplication cone
of the small cone one has
\[
 ((x,N),0)-((x,0),(y,0))=d((0,0),(0,1)).
\]
This computes reduction without dividing a chosen representative
of a cochain map by $N$.

For the product, use the multiplication cone on the compact side
and the multiplication fibre on the $\mathbf G_m$ side, written
additively. The differentials and pairing are
\begin{align*}
 (x,y)&\longmapsto(dx+Ny,-dy),&
 (a,b)&\longmapsto(da,Na-db),\\
 ((x,y),(a,b))&\longmapsto x\smile a+(-1)^{k+1}y\smile b,
              && k=\deg(x,y).
\end{align*}
The two terms involving $N$ cancel by the Leibniz rule. This is the
natural product followed by $\mu_N\to\mathbf G_m$. To verify this on sheaves use
the free two-term resolution of $\Z/N$ and include $\mu_N$ into
the fibre as the kernel, where the formula is ordinary multiplication.
It computes the same product on derived sections with compact support
in the first variable. A positive Kummer class of $u$ is represented
by $(0,-u)$. Indeed, in a termwise surjective resolution of the
Kummer sequence, for a cochain lift $Nb=u$ one has
$(db,0)-(0,-u)=d(b,0)$. At $k=2$ the product is therefore
$+y\smile u$.

The trace here agrees with that in \cite[Lemma 6.2]{V} on positive
local insertions. Indeed the map from local Brauer groups to
$H_c^3(\mathbf G_m)$ is the sum of the invariants
\cite[II, Proposition 2.1, Remark 2.2(a) and Proposition 2.6]{ADT}.
Since $F$ is totally imaginary, the ordinary complexes at infinity
agree with the convention on p.~166 of \cite{ADT}. The local insertions generate $H_c^3(\mu_N)$ because
the trace is an isomorphism to $\frac1N\Z/\Z$ by \cite[Lemma 6.2]{V}
and a single finite place realizes every invariant.
Thus the pairing just computed has value $\ell(u)/N$ modulo $\Z$.
This holds for every $N$ and every unit.

The computation fixes the scale simultaneously on the entire unit
quotient. Changing the last cone arrow from projection to negative
projection, as in the conventions compared in
\cite[Remark 5.9]{BB05} and \cite[\S2.2.1]{BB07}, negates the map
to $V$ as a whole. Changing the sign of the fibre coordinate similarly
changes all the local constant insertions together. These choices
are made on the complexes before any column is taken. Hence retaining
both possible triangle conventions leaves at most the one relative
sign asserted in the lemma.
\end{proof}

\subsection{Duality and the old Euler characteristic}

\begin{proof}[Proof of \cref{prop:zero}]
Choose a free model for $P_0$ in degrees $0,1,2$. To do this add
contractible projective pairs to make the first and last terms free.
The middle term is then stably free by vanishing of the Euler class,
so another contractible free pair suffices. The volume of any ordered
free bases differs from $\omega_0$ by an element of $K_1(R)$. This
difference has zero boundary in the simultaneous column calculation.

Let $d_0,d_1$ be the differentials. With the usual cohomological
shift convention the dual complex $C_p^0$ starts in degree $-1$ and is
\[
       (P_0^2)^*\xrightarrow{-d_1^t}
       (P_0^1)^*\xrightarrow{d_0^t}(P_0^0)^* .
\]
Here $*$ is $\Z_p$-linear duality. The coefficient of $1$ in the
group ring identifies this with the group-ring dual. In particular
$\Hom_G(W,(P_0^i)^*)$ pairs with $P_0^i\otimes_R W$ by
$(f,x\otimes z)\mapsto f(z)(x)$. On a free summand it suffices to
evaluate at $x=1$. This gives dual bases on the multiplicity spaces
without a choice of a trace normalization for a matrix factor.

On a column take adapted bases of $P_0\otimes_R W$ of the form
\[
       H_0\oplus M\longrightarrow N\oplus H_1\oplus T
           \longrightarrow D_2,
\]
where $M\to N$ and $T\to D_2$ are identity blocks and all other blocks
are zero. Write $r=\dim H_0=\dim H_1$, $m=\dim M$, $t=\dim T$.
In the graded volume the ordered factors are
\[
         H_0,\ M,\ T^{-1},\ H_1^{-1},\ N^{-1},\ D_2.
\]
Bring $N^{-1}$ next to $M$ and then $D_2$ next to $T^{-1}$.
The sign exponent is $m(t+r)+tr+t$, the last $t$ coming from
inverse-first evaluation. What remains is $\det(\lambda_S^t)$ in
the adapted cohomology bases.

On the dual complex the triple \eqref{eq:old} is represented in these
bases by
\[
 N^\vee\oplus H_1^\vee\oplus T^\vee
       \longrightarrow D_2^\vee\oplus H_0^\vee\oplus M^\vee,\qquad
 (y,x,z)\longmapsto(-z,\epsilon_S\lambda_S x,y).
\]
Its permutation and differential signs give $tm+tr+mr+t$, the same
exponent. The remaining factor is
$\epsilon_S^r\det(\lambda_S)$. The two determinants without
$\epsilon_S^r$ agree because they are transposes. Returning to the
original free bases changes the two answers by the same factor, since
dualizing inverts each change of basis and the exchange of parities
inverts it again. Thus \cref{lem:readzero,lem:coordinates} and
\eqref{eq:Tzero} leave at most the boundary of the list
$((-1)^{\dim X(W)})_\chi$. This is exactly $\Delta_S$.
\end{proof}

\section{The comparison at one}\label{sec:one}

We now use the first Tate twist over the same totally imaginary
$F/\Q$. The logarithm of an ordinary unit occurs twice, once in a
real regulator and once in a localization map. We keep both as maps
into the same determinant of $F$ and compare the resulting changes
of basis before taking any signs.

\subsection{The compact trivialization}

Let $\iota([K_1],w)$ denote the relative class of the determinant
of the compact complex with a trivialization $w$ after scalar extension,
as in \cite[Lemma 5.1]{BB05}. In this notation $K_1$ inside brackets
is the twist-one complex. The right action is converted back to the
natural left action by \eqref{eq:shapiro}. We use
\begin{equation}\label{eq:bb1}
 j_*\Art(F/\Q,1)=
 \partial(j\zeta_S^*(1))+\iota([K_1],w_{\rm BB})
\end{equation}
from \cite[Proposition 5.1, (25)--(31)]{BB10}, with $w_{\rm BB}$
the map (26) there. The hypothesis in that proposition is Leopoldt
for $F$ at all primes. Theorem 1.2(i) of \cite{Leop} gives the
injection
\[
 \OO_F^\times\otimes\Q_p\xrightarrow{\ell}
              F\otimes\Q_p=\prod_{w\mid p} F_w,\qquad
                         u\longmapsto(\log_p u)_w
\]
at every prime. For the integral localization in \cite[Lemma 4.1]{BB10},
a kernel would therefore consist of $p$-power roots of unity. They
inject into the principal units in every completion over $p$.
This checks the integral hypothesis as well. The compact complexes
agree at each finite precision by \eqref{eq:shapiro} and the comparison
preceding the proof of \cite[Lemma 4.1]{BB10}.

Let $D=F$, $U=\Q\otimes\OO_F^\times$, $Y=\Q[S_{\infty,F}]$ and
$A_0=\Q$ with trivial action. Let $B$ be the conjugation invariants
in the Betti space on the embeddings of $F$ with Tate twist one.
Thus, on each conjugate pair a basis vector has entries $2\pi i$
and $-2\pi i$. Equations (27)--(30) of \cite{BB10} use the following
two real sequences and one $p$-adic sequence, with scalar extensions understood.
\begin{equation}\label{eq:sequences}
\begin{aligned}
 &0\longrightarrow B\xrightarrow{\iota_B}D\xrightarrow{\pi_\infty}
                       Y\longrightarrow0,\\
 &0\longrightarrow U\xrightarrow{\reg}Y\xrightarrow{\mathrm{sum}}
                       A_0\longrightarrow0,\\
 &0\longrightarrow U\xrightarrow{\ell}D\longrightarrow Z\longrightarrow0.
\end{aligned}
\end{equation}
Here $\pi_\infty$ adds the two entries in a conjugate pair in embedding
coordinates and $\reg$ has entries $2\log|\sigma_w(u)|$.
The $p$-adic Betti coordinate uses the compatible roots
$\exp(2\pi i/p^n)$ at the chosen embedding in each pair.
In degrees $1,2,3$ the compact cohomology after inverting $p$ is,
respectively, $B,Z,A_0$ in these coordinates. The last map uses
the sum of the local invariants. Thus $w_{\rm BB}$ acts on
\[
             [B]^{-1}[Z][A_0]^{-1}.
\]
It inserts a pair $[U][U]^{-1}$, uses the third sequence to form
$[D]$, and uses the first two to cancel the remaining factors.
This describes the determinant maps in (26), with graded
interchanges throughout.

\subsection{Comparison of maps before taking determinants}

Read a column $W$ by \eqref{eq:direct} and continue to denote the
resulting spaces by the same letters. The relevant dimensions are
\begin{equation}\label{eq:size}
 \dim B=b,\quad\dim U=u,\quad\dim A_0=a,\quad
 \dim D=b+u+a,\quad\dim Z=b+a ,
\end{equation}
where $(b,u,a)$ is \eqref{eq:dims}. Indeed on the untwisted Betti
space the plus dimension is $\dim W^{c=1}$, and the second sequence
removes $a$ dimensions.

\begin{lemma}\label{lem:period}
The period, regulator, trace and unit localization in
\cite[Definition 3.1]{A} are the maps in \eqref{eq:sequences} with
the following conventions.
The real acyclic complex is
\[
 B\oplus U \xrightarrow{(\iota_B,-\widetilde{\reg})} D
           \xrightarrow{-\Tr} A_0,\qquad
 \Tr=\mathrm{sum}\circ\pi_\infty ,
\]
where the tilde denotes a lift. In the finite cone the map from $U$
to the tangent term $D$ is $-\ell$. The remaining cohomology
coordinates agree up to signs on whole blocks $B,Z,A_0$.
\end{lemma}

\begin{proof}
We first use the regular coefficient. Evaluation at the identity
identifies $(F\otimes\Q[G])^G\eta$ with $F$, where $\eta$ is the
geometric de Rham generator of the Tate line. The inverse sends
$x$ to $\sum_g gx\otimes[g]\eta$. The same formula holds for ordinary
units without $\eta$. For a fixed embedding $\sigma$ the entries
are indexed by $\sigma g$. A dual Betti plus vector
$[g]^\vee+[cg]^\vee$ on the untwisted partner gives the sum of
these two entries in \cite[(3.2)]{A}. Its evaluation on a regulator
is therefore $2\log|\sigma g(u)|$. The twisted Betti vector has
opposite signs, with period $2\pi i$. The invariant covector
$\sum_g[g]^\vee$ gives the full trace. This proves the assertion
at infinity by \cite[(3.3)]{A}.

The different scales on two of the spaces after taking a column
are important. Under $[g]\mapsto gz$ with $z\in W$ the maps are
\[
 \begin{array}{ll}
 D,\ U: & x\otimes z\longmapsto \displaystyle\sum_{g\in G}gx\otimes gz,\\[3pt]
 A_0: & 1\otimes z\longmapsto
     \bigl(f\mapsto f(z)\bigr),\qquad f\in(W^\vee)^G .
 \end{array}
\]
Pairing the first formula for $D$ against $f$ gives $\Tr(x)f(z)$.
This verifies the second normalization. The finite trace is compatible
with the same formulas since the dual pairing on the sheets is a sum
and $\inv_v\mathrm{cor}_{w/v}=\inv_w$.
On the identity sheet the induced Kummer class is the class of the
given unit. These are the transport maps of
\cite[Propositions 2.4 and 3.2]{A}. In particular averaging the first
formula while keeping the trace coordinate fixed would change a
determinant.

We spell out the tangent normalization. For the positive Tate
generator $e$ and Fontaine period $t_p$ the convention is
$\eta=-e/t_p$ by \cite[(12.7)]{XIV} and \cite[(3.1)]{A}.
For a local unit $x$ take compatible roots and write $L_x$ for
the logarithm of their Teichmüller lift, first taking a power close
to one and then dividing back. With $\kappa_x$ the positive Kummer
cocycle in the coordinate $e$, the calculation preceding
\cite[(12.7)]{XIV} gives
\[
 \varphi L_x=pL_x,\qquad
 \gamma L_x-L_x=\kappa_x(\gamma)t_p,\qquad
 \theta L_x=\log_p x .
\]
Equivalently one can compute first on algebraic units in the local
field and pass to limits on the principal units. The Frobenius-fixed
lift $L_x e/t_p$ has difference $\kappa_x(\gamma)e$ and tangent
image $-\log_p(x)\eta$. Thus the \emph{negative} connecting map
of \cite[\S4.2]{A} sends $+\log_p(x)\eta$ to positive Kummer.
The logarithms of sufficiently deep principal units span each
$F_w$ after inverting $p$, also at two. In the cone the projection
of the filled complex to the finite conditions has the additional
minus sign of \cite[p.~14]{A}. This gives $-\ell$.

Finally, the change of fibre conventions can be seen on cochains.
In local and global order the shifted mapping cone in
\cite[\S\S2.2 and 3.3]{BB10} has differential
$(v,x)\mapsto(-dv-\mathrm{res}\,x,dx)$.
The map $(v,x)\mapsto(-x,v)$ preserves local insertion in our fibre.
The Betti and final invariant coordinates are given by such
insertions. For the middle coordinate, lifting a local unit
$(v,0)$ in the compact Kummer sequence gives differential
$(-d\widetilde v,0)$, the negative of local Kummer insertion.
See \cite[(9)--(11)]{BB10}. At a finite level this follows by computing the boundary on a
lift through the power map in a termwise surjective resolution.
After passage to the limit and inversion of $p$ the local principal
units map onto $Z$ by \cite[Lemma 4.1 and (27)]{BB10}.
Thus the possible change on the quotient $Z$ is a single sign. In particular it cannot depend on the individual
places above $p$.
\end{proof}

\subsection{The ratio of the two trivializations}

Write $w_{\rm A}(W)$ for the trivialization of $[K_1]$ on this
column corresponding to the element of $[P_1]$ given by
\begin{equation}\label{eq:wA}
 D_S(W)^{-1}\rho_{p,S}\bigl(j\rho_\infty^{-1}(1)\bigr),
 \qquad
 D_S(W)=\prod_{v\in S_f}\det(1-q_v^{-1}\phi_v\mid W^{I_v}).
\end{equation}
Here $\phi_v$ acts by geometric Frobenius on the inertia invariants
of the untwisted representation $W$. The algebraic Euler factors are viewed in $\Cp$. We use the shift
pairing $[K_1][K_1[1]]\to\vb1$ throughout. By
\cite[Lemma 3.5]{BB05} it passes to cohomology with the same
convention. Let $d$ be the integral trivialization corresponding
to $\omega_1$. By \eqref{eq:orientation},
\begin{equation}\label{eq:d}
                 d_W=jL_S^*(\chi^\vee,1)\,w_{\rm A}(W).
\end{equation}

\begin{lemma}\label{lem:ratio}
The ratio $s(W)=w_{\rm BB}(W)w_{\rm A}(W)^{-1}$ is a sign
depending only on $(b,u,a)$. It is multiplicative under direct sums.
\end{lemma}

\begin{proof}
We first verify that no local dimensions outside \eqref{eq:size}
can enter the sign. At $p$ the finite condition has differential
$x\mapsto((1-\varphi)x,\mathrm{pr}\,x)$. Take the tangent subcomplex
$D[-1]$ first, as in \cite[Definition 3.1, p.~19]{A}. Its quotient
is the crystalline pair with differential $1-\varphi$. This quotient
and all the other finite pairs are acyclic, since the untwisted
Frobenius eigenvalues are roots of unity. Their identity volumes
contract to the factors of $D_S(W)$, including the crystalline factor
by \cite[Propositions 2.4 and 3.2]{A}. An acyclic pair has total
degree zero. Moving it as a whole introduces no sign, and the
subcomplex order just specified fixes the order within the pair.
Thus division in \eqref{eq:wA} removes these pairs completely.

For the remaining determinant calculation use the short exact
sequence with subcomplex $\mathcal F$, middle term
$\Cone(-\pi)$ and quotient the shifted filled complex, as at zero.
The filled cohomology in degrees zero through three is
$0,U,0,A_0$ by \cite[(3.4)]{A}. By \cref{lem:period} the resulting
cohomology sequence, with zero terms at the ends understood, is
\[
  B\xrightarrow{\sim} B\longrightarrow U
    \xrightarrow{-\ell}D\longrightarrow Z\longrightarrow0
    \longrightarrow A_0\xrightarrow{\sim} A_0 .
\]
The first and last isomorphisms are the indicated insertions and
trace identifications. Compatibility of determinants with the exact
cohomology sequence and with shift
\cite[Theorem 3.3 and Lemma 3.5]{BB05} allows us to do every
remaining operation on these spaces. In particular no rank of a
boundary in a chosen integral resolution occurs.

Choose bases $\vb b,\vb u,\vb a,\vb z$ of $B,U,A_0,Z$, respectively.
On the common extension of $D$ to $\Cp$ use the two bases
\begin{equation}\label{eq:bases}
 r=(\iota_B\vb b,\widetilde{\reg}\,\vb u,\widetilde{\vb a}),
 \qquad q=(\ell\vb u,\widetilde{\vb z})=rC ,
\end{equation}
where the lift of $\vb a$ is through $\Tr$. The columns of $r$ are
transported by $j$. The following computation keeps the scalar
$\det C$ even though it can vary with the column.

On $[\vb b]^{-1}[\vb z][\vb a]^{-1}$ the map $w_{\rm BB}$ first
inserts $\vb u$ and its inverse. The third sequence of
\eqref{eq:sequences} then gives the volume $[q]$ in the numerator.
The other two evaluate $[r]$ against the Betti, unit and trace
volumes, so the answer is $\pm\det C$. For $w_{\rm A}$ the real
complex of \cref{lem:period} gives the volume
$[\vb b][\vb u][r]^{-1}[\vb a]$ up to sign at real value one.
Substitute $[r]^{-1}=(\det C)[q]^{-1}$ and cancel the unit columns
against $\ell\vb u$. This gives
$\pm\det C\,[\vb b][\vb z]^{-1}[\vb a]$ in the shifted line.
Pairing with the same unshifted basis again gives $\pm\det C$.
Changes of lifts in \eqref{eq:bases} are triangular with identity
diagonal. Every map remaining after cancellation of $\det C$ is a
block identity, a whole-block negation, a graded interchange or the
evaluation of a dual pair. Their dimensions are all specified by
\eqref{eq:size}, proving the first assertion.

For the second assertion use the same direct-sum isomorphism of
the source determinant for both maps. For $w_{\rm A}$ compatibility
with this isomorphism is \cite[Proposition 3.2]{A} and multiplicativity
of $D_S$. For $w_{\rm BB}$ it follows by applying the column functor
to (26) of \cite{BB10}. Indeed the functor associated to $W_1\oplus W_2$
is the direct sum of the two functors, and the exact-sequence
isomorphisms commute with that direct sum by graded symmetry.
The shift pairing is common to the two constructions.
Consequently the source reordering cancels in the ratio. This also
proves multiplicativity for columns with repetitions.
\end{proof}

\begin{proof}[Proof of \cref{prop:one}]
On the quotient $A$ choose an odd character, a nontrivial even character
and the trivial character. Under \eqref{eq:dims} they realize the three standard basis vectors
of $\Z^3$, also when $p=2$. Denote their ratios by $s_-,s_+,s_0$.
Comparing $W$ with a direct sum of these characters of respective
multiplicities $b,u,a$ gives the product in \cref{prop:one} by
\cref{lem:ratio}.

Since $d$ is integral, \cite[Lemma 5.1]{BB05} gives
$\iota([K_1],w_{\rm BB})=\partial(w_{\rm BB}d^{-1})$, reading the
automorphism by its reduced norm. In the $\chi^\vee$-coordinate,
\eqref{eq:d} makes this automorphism $s(W)/jL_S^*(\chi^\vee,1)$.
The denominator cancels the first term of \eqref{eq:bb1}. This proves
the proposition and completes the two comparisons required for
\cref{thm:main}.
\end{proof}

\section{Root numbers and epsilon constants}\label{sec:classes}

Return to an arbitrary finite Galois extension $L/K$ with group $G$.
The following consequences use the comparison theorems of
Breuning and Burns. We record the intervening maps since the three
class group statements lose different parts of the relative information.

\begin{corollary}[Global epsilon constants]\label{cor:epsilon}
The Bley--Burns global equivariant epsilon constant conjecture holds
for $L/K$. More precisely,
\[
 \Art^{\loc}(L/K,1)=0\quad\text{in }K_0(\Z[G],\Q),
 \qquad
 \sum_{v\mid p}\operatorname{ind}_{G_w}^G R_{L_w/K_v}=0
           \quad\text{in }K_0(\Z_p[G],\Q_p)
\]
for every prime $p$. Here one chooses $w\mid v$, $G_w$ is its
decomposition group and $R_{L_w/K_v}$ is the local class of Breuning
in the convention of \cite[Conjecture 18]{BD}.
For odd $p$ one has $R_{B/A}=0$ for every finite Galois extension of
local fields $B/A$ with $A/\Q_p$ finite.
\end{corollary}
\begin{proof}
The functional equation comparison \cite[Theorem 5.2]{BB07} gives
\begin{equation}\label{eq:epsilon}
 \Art^{\loc}(L/K,1)
      =\psi^*\Art(L/K,0)-\Art(L/K,1)=0
\end{equation}
in the real relative group by \cref{thm:main}. The identification
with the global conjecture is \cite[Remark 5.4]{BB07}. The global
class lies in the embedded rational relative group, which decomposes
into its $p$-parts \cite[\S\S3.6 and 5.2]{JN}. The sum in the statement
is its $p$-part by \cite[Theorem 19]{BD}. Since the vanishing holds
for every upper and lower number field, part (ii) of that theorem
applies for each odd $p$.
\end{proof}

The superscript $\loc$ in \eqref{eq:epsilon} belongs to a global
class. At two the sum formula permits cancellation between different
places and does not by itself imply the vanishing of a single local class.

\begin{corollary}[Chinburg's three formulas]\label{cor:omega}
In the locally free class group $\Cl(\Z[G])$ one has
\[
 \Omega(L/K,1)=0,\qquad
 \Omega(L/K,2)=\Omega(L/K,3)=W_{L/K},
\]
where $W_{L/K}$ is the Cassou-Noguès--Fröhlich class of the symplectic
Artin root numbers. Chinburg's strong Stark conjecture and the lifted
root number conjecture of Gruenberg, Ritter and Weiss hold for $L/K$.
\end{corollary}
\begin{proof}
Let $\partial^0$ forget the relative trivialization.
The following three images are computed in \cite{BB07}.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Class & Image under $\partial^0$ & Location in \cite{BB07}\\
\midrule
$\Art(L/K,1)$ & $\Omega(L/K,1)$ & proof of Proposition 3.6(ii)\\
$\psi^*\Art(L/K,0)$ & $W_{L/K}-\Omega(L/K,3)$ & Proposition 4.4(iii)\\
$\Art^{\loc}(L/K,1)$ & $W_{L/K}-\Omega(L/K,2)$ & Remark 5.5\\
\bottomrule
\end{tabular}
\end{center}
The left column vanishes by \cref{thm:main,cor:epsilon}. The last
two assertions follow already from the zero equality by
\cite[Proposition 4.4(ii),(iv)]{BB07}.
\end{proof}

\section{Integral Rubin--Stark elements at finite level}\label{sec:rubin}

We use only the zero part of \cref{thm:main}. Throughout this section
$L/K$ is a finite Galois extension of number fields, with group $G$.
Let $S$ contain the archimedean and ramified places and let $T$ be a
finite set of places disjoint from $S$. There is no largeness condition
on $S$. Put
\[
 U_{S,T}=\{u\in U_S:u\equiv1\bmod w\text{ for all }w\mid T\}.
\]
For a finite place $v$ put $q_v=\mathrm Nv$. For $v\in T$ let
$\sigma_v$ be arithmetic Frobenius at a chosen place over $v$. Use the central element
\begin{equation}\label{eq:theta}
 \theta^*_{S,T}=\gamma_T\,\zeta_S^*(0)^\#,\qquad
 \gamma_T=\prod_{v\in T}\Nrd_{\Q[G]}(1-q_v\sigma_v^{-1}).
\end{equation}
Its $\chi$-coordinate is the leading coefficient at zero for
$\chi^\vee$ with the $S$-factors deleted and the $T$-factors
$\det(1-q_v^{1-s}\sigma_v^{-1}\mid W_\chi)$ inserted.
All these latter factors are nonzero at zero.

\subsection{Removing the auxiliary places}\label{sec:aux}

Let $C_{S,T}$ be the complex of \cite[Lemma 5.1]{BS}, the shifted
$\Z$-dual of the modified compact complex of
\cite[Proposition 2.4]{BKS}. It has a bounded locally free model
of rational Euler class zero. Its only possible cohomology is
\begin{equation}\label{eq:units}
 H^0(C_{S,T})=U_{S,T},\qquad
 0\longrightarrow\Cl_S^T(L)\longrightarrow H^1(C_{S,T})
          \longrightarrow X_S\longrightarrow0 ,
\end{equation}
where the first term of the sequence is the finite ray class group
of the $S$-integers. Hence $\lambda_S$ trivializes it over $\R$.

\begin{proposition}\label{prop:LTC}
For every $S,T$ as above one has
\begin{equation}\label{eq:LTC}
              \Eul(C_{S,T},\lambda_S)=\bdy(\theta^*_{S,T}).
\end{equation}
\end{proposition}

\begin{proof}
We spell out the change of sets from \cite[proof of Proposition 5.1(i),
(25)--(30)]{W2} to keep track of \eqref{eq:old} and to allow
$U_{S,T}$ to have torsion. The torsion-freeness requirement in
\cite[(7)]{W2} will not be needed. We use the unmodified change of
$S$ in (29) there and the residue-field resolutions (25), with
the triangles of \cite[Lemma 5.1(ii),(iii)]{BS}. We use the following special case of
additivity. In a triangle of perfect complexes concentrated in
cohomology over $\R$ in degrees $0,1$, suppose cohomology gives
short exact sequences in both degrees and the trivializations
respect them. Then $\Eul$ is additive. Indeed, for the Euler
characteristic $\chi_G$ this follows from \cite[Lemma 2.5]{BB07}.
Both kernel terms there vanish and the comparison after splitting
is triangular with identity diagonal. By \cite[Theorem 6.2 and
Remark 6.4]{BB05} the correction from $\chi_G$ to $\Eul$ is
the boundary of $-\id$ on $H^1$ over $\R$, which is itself additive.

First take $T=\varnothing$ and enlarge $S$ to $\Sigma_0=S\cup Q$
so that $\Pic(\OO_{L,\Sigma_0})=0$, using only places $Q$ split
completely in $L/K$ outside $S\cup T$. For existence, the Hilbert
class field of $L$ is Galois over $K$ by maximality. For each generator
of the ideal class group of $L$ choose the corresponding automorphism
over $L$. Chebotarev over $K$ realizes it as a Frobenius at a chosen
prime of the Hilbert class field outside the excluded set. Its
restriction to $L$ is trivial and the prime of $L$ below it has the
desired ideal class \cite[Chapter V, Example 3.9 and Theorem 3.23]{CFT}.
For $\Sigma_0$, \cite[Proposition 3.5(e),(f)]{Bu} and
\cite[Propositions 2.4 and 2.9]{BKS} identify
$C_{\Sigma_0,\varnothing}$ with $\Psi_{\Sigma_0}$ in the unit and
place coordinates. Thus \eqref{eq:Tzero} and \cref{thm:main} give
\eqref{eq:LTC} for this pair of sets.

The triangle for adding $Q$ is
\[
 C_{S,\varnothing}\longrightarrow C_{\Sigma_0,\varnothing}
       \longrightarrow Y_Q[0]\oplus Y_Q[-1]\longrightarrow
                        C_{S,\varnothing}[1].
\]
Here $Y_Q=\Z[Q_L]$. The two quotient maps after tensoring with $\R$
are valuations and projection of places
\cite[(29) and the diagram following (30)]{W2}. The regulator on
the quotient is multiplication by $\log q_v$ on each $v$-summand.
Since each such summand is free of rank one over $\Z[G]$, its
contribution to $\Eul$ is $\bdy(\Nrd_{\R[G]}(\log q_v))$.
In the $\chi$-coordinate this scalar inside the boundary is
$(\log q_v)^{\chi(1)}$, exactly the leading factor removed at $v$.
Additivity therefore gives \eqref{eq:LTC} for $S,\varnothing$.

Finally \cite[Lemma 5.1(iii)]{BS} gives a triangle from $C_{S,T}$
to $C_{S,\varnothing}$ with third term
$\bigoplus_{w\mid T}\kappa(w)^\times[0]$. Here $\kappa(w)$ is
the residue field. For each $v\in T$ the corresponding term has
free resolution in degrees $-1,0$
\[
 \Z[G]\xrightarrow{x\mapsto x(1-q_v\sigma_v^{-1})}\Z[G]
\]
by \cite[(25)]{W2}. In \eqref{eq:old} the map goes from even to odd,
so this term contributes the boundary of the inverse reduced norm.
The first arrow of the triangle is an isomorphism on real cohomology
respecting $\lambda_S$. Thus
$\Eul(C_{S,T},\lambda_S)=\Eul(C_{S,\varnothing},\lambda_S)+\bdy(\gamma_T)$.
This proves the assertion without requiring $\gamma_T$ to be an
integral unit at any prime.
\end{proof}

In this argument the $p$-dependent $S$ used in the cochain comparisons
has already disappeared through \eqref{eq:local} and the independence
of the global class. We never identify compact Galois cochains with
étale cochains on an open set on which $p$ is not invertible.
In particular $T$ may contain places above $p$.

\subsection{The projected element and its integral lattice}

Fix $p$ and $j:\C\simeq\Cp$, let $R=\Z_p[G]$ and $A=\Q_p[G]$,
and abbreviate $U=\Z_p\otimes U_{S,T}$ and $X=\Z_p\otimes X_S$.
We recall the reduced exterior powers with the ordered bases of
\cite[\S\S2.1--2.2]{BS}. On a split factor of character $\chi$ put
\[
 n_\chi=\chi(1),\qquad M_\chi=W_\chi^\vee\otimes_{\Cp[G]}(\Cp\otimes M),
\]
where the dual denotes a row space with the right matrix action.
The $\chi$-space for the reduced $a$-th exterior power is the ordinary
exterior power of degree $an_\chi$ of $M_\chi$. For an ordered
$a$-tuple of elements, each element contributes the $n_\chi$
rows from the ordered dual basis, in order. We denote this product
by $\rwed$. In particular $a$ linear forms evaluated on $a$
elements give the reduced norm over the opposite algebra of the
matrix of values \cite[(2.1.4)--(2.1.7)]{BS}.

Write $\xi(R)$ for the Whitehead order, the $\Z_p$-span of the
reduced norms of all square matrices over $R$. Products correspond
to block sums. With the scalar extension conventions of \cite{BS}
the reduced Rubin lattice is
\begin{equation}\label{eq:lattice}
 \bigcap_R^a U=
 \left\{x\in\rwed_A^a(\Q_p\otimes U):
     \bigl(\rwed_{i=1}^a\Phi_i\bigr)(x)\in\xi(R)
                  \text{ for all }\Phi_i\in\Hom_R(U,R)\right\}.
\end{equation}
In the abelian case this is the exterior bidual, with $\xi(R)=R$.

Let $\Sigma\subsetneq S$ consist of $a$ places split completely
in $L/K$. Choose an ordering, a place $v_0\in S\setminus\Sigma$,
and places $w_v$ above the places of $S$. Projection gives a split
surjection
\begin{equation}\label{eq:projection}
        \alpha:X\longrightarrow \Z_p[\Sigma_L]\simeq R^a ,
        \qquad w_v-w_{v_0}\longmapsto \vb e_v\quad(v\in\Sigma).
\end{equation}
The order of vanishing of the $\chi^\vee$-factor at zero is
$h_\chi=\dim X_\chi$ by \cite[(6.2.3)]{BS} and self-duality of
$X_S$ over $\Q$. Thus $h_\chi\ge an_\chi$. Put
$e=\sum_{h_\chi=an_\chi}e_\chi$ with $e_\chi$ the primitive central
idempotents over a splitting field. This sum belongs to the centre
of $A$ since it selects exactly the components where $\ker\alpha$
vanishes rationally. By \cite[Definition 6.5]{BS} the element
$\eps^\Sigma=\eps^\Sigma_{L/K,S,T}$ is given, after transport by $j$, by
\begin{equation}\label{eq:RS}
    (\rwed^a\lambda_S)(\eps^\Sigma)
       =e\,j(\theta^*_{S,T})\,\rwed_{v\in\Sigma}(w_v-w_{v_0}).
\end{equation}
Indeed multiplying each function by $s^{-an_\chi}$ and taking the
value at zero keeps exactly these leading terms. Any two lifts under
\eqref{eq:projection} agree on the selected components.

\begin{theorem}[Finite Rubin--Stark elements]\label{thm:rs}
If $U$ is $\Z_p$-torsion-free, then $\eps^\Sigma\in\bigcap_R^a U$.
This holds for every $p,j$ and all the above data, including $a=0$.
\end{theorem}

We give the deduction from \eqref{eq:LTC} explicitly. It uses the
free quotient method of \cite[Proposition 5.6(iii),(iv)]{W1}.
The point of working directly with the relative class is that a
single simultaneous comparison of reduced norms suffices, with no
assertion of global primitivity in the presence of symplectic factors.

\subsection{What can be prescribed in a presentation}

There is a distinction between prescribing images in \eqref{eq:projection}
and prescribing them in the whole of $X$. We quantify it first.

\begin{proposition}[Cokernel of the place differences]\label{prop:cokernel}
Let $H$ be the subgroup of $G$ generated by the stabilizers of the
\emph{chosen} $w_v$ for all $v\in S$. Let $X'$ be the $R$-span of
$w_v-w_{v_0}$ for all $v\ne v_0$ in $S$. Then
\[
  X/X'\simeq \ker\bigl(\Z_p[G/H]\xrightarrow{\mathrm{sum}}\Z_p\bigr)
\]
as left $R$-modules. In particular the prescribed differences generate
$X$ if and only if $H=G$.
\end{proposition}
\begin{proof}
Send $gw_v$ to $gH$ in each orbit of the permutation module.
This is well defined since each stabilizer lies in $H$. Modulo $X'$
all the $w_v$ have the same class, which is therefore fixed by $H$.
Thus $gH\mapsto gw_{v_0}\bmod X'$ gives an inverse on the quotient
of the permutation module. Both maps preserve augmentation.
\end{proof}

\begin{example}\label{ex:s3}
In \cite[Lemma 6.15(i) and (6.3.3)]{BS}, the images of the target basis
in $X$ are required to be precisely these $|S|-1$ differences followed
by zeros. This need not be possible. Let $L$ be the splitting field
of $f(x)=x^3-4x+1$ over $\Q$. The only possible rational roots are
$\pm1$, neither of which is a root. The discriminant $229$ is prime,
positive and nonsquare, so $L$ is totally real with group $S_3$.
Only $229$ ramifies. At $229$ the reduction has a double root at $29$
and a distinct simple root. The inertia group is nontrivial since the
squarefree discriminant is the field discriminant of the cubic field.
It fixes the simple root by Hensel lifting and is therefore generated
by a transposition. Its normalizer has order two, so the decomposition
group also has order two. At $37$ the roots modulo $37$ are $8,13,16$.

Take $p=37$, $S=\{\infty,229,37\}$, $T=\varnothing$. The units have
no $37$-torsion. The subgroup $H$ has order two, so the cokernel has
$\Z_{37}$-rank two. Equivalently, $X$ has rank $6+3+6-1=14$
whereas two group-ring generators span rank at most $12$.
This contradicts the full prescription in the cited version.
For the choice $v_0=229$ the projection onto the two split
places has rank $12$, as required.
\end{example}

\begin{lemma}[Free quotient]\label{lem:free}
Under the hypotheses of \cref{thm:rs}, the completion of $C_{S,T}$
has a model $R^d\xrightarrow{D}R^d$ in degrees $0,1$ in which the
map from the target through $H^1$ and $X$ to $R^a$ is projection
onto the first $a$ coordinates. In particular the first $a$ rows
of $D$ vanish. Every $R$-linear map $U\to R$ extends to the source.
\end{lemma}
\begin{proof}
Start with the locally free model in \cite[Lemma 5.1]{BS}.
It becomes a complex of free $R$-modules, of alternating rank zero.
Split off acyclic pairs from the right through all degrees above one.
At the leftmost negative degree the differential is injective.
Its cokernel is an extension of the next differential's image by the
next cohomology group, hence is free over $\Z_p$ by \eqref{eq:units}
and the hypothesis on $U$. The injection therefore splits over
$\Z_p$. For the splitting over $R$ use the coefficient of $1$ to obtain
\[
 \Hom_R(M,R)\simeq\Hom_{\Z_p}(M,\Z_p),\qquad
 f\longmapsto [1]f ,
\]
with inverse $\ell\mapsto(m\mapsto\sum_g\ell(g^{-1}m)g)$.
Thus each map to a finite free module, and hence to a projective
summand, extends across a $\Z_p$-split injection. Apply this to the
identity of the leftmost term and repeat. The remaining two projectives
have the same $K_0(R)$-class. After adding the same projective summand
to both they are isomorphic, and adding a common complement makes
both free. These additions are contractible pairs.

Choose lifts $x_i$ of the standard basis of $R^a$ in the target.
Add $a$ identity pairs and replace the new target vectors $f_i$
by $f_i+x_i$. Use these vectors to clear the projected coordinates
of the old basis by elementary operations. Order the new vectors
first. This proves the projection assertion. Finally $R^d/U$
is the image of $D$ and is free over $\Z_p$. The extension assertion
follows from the same coefficient-of-$1$ argument.
\end{proof}

The same stabilization shows precisely when the stronger prescription
is possible if one only asks for existence. If $H=G$ in
\cref{prop:cokernel}, lift all the prescribed differences to the
target and add one identity pair for each. Since the differences
generate $X$, each old basis image in $X$ is a linear combination of
the new images. Subtract these combinations from the old vectors.
This second elementary operation does not require independence of the
differences. Conversely, surjectivity onto $X$ forces $H=G$ by
\cref{prop:cokernel}. This criterion concerns the fixed choices of
places and makes no claim of canonicity.

\subsection{A single reduced norm for every integral test}

\begin{proof}[Proof of \cref{thm:rs}]
Use the two free bases of \cref{lem:free}. Over $\Cp$ split the
source as the kernel of $D$ and a complement $P'$, and split the target
as a lift of the cokernel and the image. Define $\Theta$ to send
the kernel by $\lambda_S$ into the lifted cokernel, using
\eqref{eq:units}, and the complement by $D$ to the image.
This is exactly the even-to-odd map of \eqref{eq:old}. Consequently
\eqref{eq:LTC}, \eqref{eq:local} and the relative exact sequence give
\begin{equation}\label{eq:factor}
       u=\frac{j(\theta^*_{S,T})}{\Nrd(\Theta)}
          \in\Nrd(K_1(R))\subseteq\xi(R)^\times .
\end{equation}
Here $\Nrd(\Theta)$ uses the free bases to identify source and
target. Its $\chi$-entry is the determinant on the row multiplicity
space. Changes of splitting are unipotent.

For $\Phi=(\Phi_i)_{i=1}^a$ with $\Phi_i:U\to R$ left linear,
choose extensions $\widetilde\Phi_i$ to the source. With $D_{>a}$
the remaining rows of $D$, we claim
\begin{equation}\label{eq:test}
  \left(\bigl(\rwed_i\Phi_i\bigr)(\eps^\Sigma)\right)_\chi
   = u_\chi\det\begin{pmatrix}\widetilde\Phi\\ D_{>a}\end{pmatrix}_{\!\chi}.
\end{equation}
If $h_\chi>an_\chi$, \eqref{eq:RS} has zero component and
the rows from $D$ have rank $dn_\chi-h_\chi<(d-a)n_\chi$.
Otherwise let $Q_\chi$ be the change of basis whose columns are first
a basis of the kernel and then the inverse images under
$D_\chi|_{P'_\chi}$ of the last $(d-a)n_\chi$ target basis vectors.
These lifts exist and are unique in $P'_\chi$ since the image has
precisely that dimension and vanishes on the first rows.
Let $B_\chi$ be the matrix of $\alpha\lambda_S$ on this kernel.
It is invertible because the map induced by $\alpha$ on the
cokernel is now an isomorphism. Multiplication on the right by
$Q_\chi$ makes both matrices block triangular, giving
\[
 \det\Theta_\chi=\frac{\det B_\chi}{\det Q_\chi},
 \qquad
 \det\begin{pmatrix}\widetilde\Phi\\D_{>a}\end{pmatrix}_{\!\chi}
       =\frac{\det(\Phi|_{U_\chi})}{\det Q_\chi}.
\]
The place differences in \eqref{eq:RS} give the standard ordered
volume under $\alpha$. The coefficient in the kernel basis is thus
$j(\theta^*_{S,T})_\chi/\det B_\chi$. This proves \eqref{eq:test}
with the kernel first and the quotient first, so no interchange of
these blocks is involved.

The determinants on the right of \eqref{eq:test} are coordinates of
one reduced norm. Indeed if $M_{ij}$ is output $i$ on source vector
$j$, the map for left modules uses the opposite ring. On the
multiplicity space its $(i,j)$-block is $\rho_\chi(M_{ij})^t$,
with $\rho_\chi$ the representation matrix. The full determinant is
therefore the $\chi$-coordinate of $\Nrd_A(M^t)$. This also follows
from \cite[(2.1.7)]{BS}. There is no further inversion of group
elements. Since $M$ is integral, \eqref{eq:factor} shows that every
test lies in $\xi(R)$.

For completeness these tests also put the vector in the required
rational space. On the support $e$ one has
$e(\Q_p\otimes U)\simeq(Ae)^a$ by semisimplicity and the split
multiplicities. Use an $Ae$-basis and the dual coordinate maps
precomposed with $e$. Multiply all the maps by $p^k$ for a common
$k$ making their restrictions to $U$ integral. In each retained
component the exterior space is a top exterior line and the resulting
test is its coefficient in the chosen volume times $p^{kan_\chi}$.
This multiplier is the component of the invertible central element
$\Nrd_A(p^k)^a$. The test belongs to $\xi(R)$, so the coefficient
belongs to $e\,\mathrm Z(A)$, with $\mathrm Z(A)$ the centre of $A$.
This proves rationality in \eqref{eq:lattice}. The case $e=0$ is
immediate and for $a=0$ the test is empty and evaluates the central
element itself. This proves the theorem.
\end{proof}

\subsection{Rubin's two formulations}

Suppose now that $G$ is abelian. Put $\Lambda=\Z[G]$ and
$\mathcal U=U_{S,T}$. We first record the integral determinant
equality so that other consequences of the abelian leading term
conjecture can be applied with their original hypotheses.

\begin{corollary}\label{cor:abelian}
For all $S,T$ as above the regulator contraction of
\cite[Proposition 3.4(iii)]{BKS} satisfies
\begin{equation}\label{eq:abelian}
      \tta_{\lambda_S}(\det_\Lambda C_{S,T})
             =\theta^*_{S,T}\Lambda\quad\text{in }\R[G].
\end{equation}
If $\mathcal U$ is torsion-free and $\Sigma$ consists of $r$ split
places with $|S|\ge r+1$, both Conjectures B and B$'$ of
\cite[\S2.1]{Rub} hold.
\end{corollary}

\begin{proof}
For a commutative order, send the relative triple $(M,g,N)$ to the
invertible lattice $\det(g)(\det M)(\det N)^{-1}$ in the scalar ring.
This respects the relations of composition and of short exact
sequences, and sends the boundary of a scalar to its principal
lattice. We check the sign in applying this operation to \eqref{eq:LTC}.

A projective model of $C_{S,T}$ can be taken in degrees $-1,0,1$.
Split off higher degrees from the right. Below degree $-1$ the
leftmost injection has $\Z$-free cokernel since its next cohomology
is zero. The coefficient-of-$1$ argument of \cref{lem:free} over
$\Z$ splits it. This stops at $-1$ even if $\mathcal U$ has torsion.
Take adapted bases over each split factor in the order
\[
       T_0\longrightarrow (A_1,H_0,M_1)
                   \longrightarrow(H_1,B_1),
\]
with identity blocks $T_0\to A_1$ and $M_1\to B_1$.
The triple in \eqref{eq:old} sends $(x,h,y)$ to
$(x,\lambda_S h,y)$ in the ordered target $(T_0,H_1,B_1)$.
For the graded determinant the factors are
$T_0^{-1},A_1,H_0,M_1,B_1^{-1},H_1^{-1}$.
The only difference comes from inverse-first evaluation on $T_0$.
This is the determinant of $-\id$ on the integral term in degree
$-1$ and preserves the lattice. For the remaining two-term calculation
this agrees with \cite[Lemma 4.3]{BKS}. If the kernel has dimension
$r$ in a source of dimension $d$, contraction of the last $d-r$
columns first has sign $(-1)^{r(d-r)}$, cancelled by the explicit
prefactor there. Thus \eqref{eq:LTC} gives
\eqref{eq:abelian} with the indicated regulator.
This is the unit-side form of the leading term conjecture in
\cite[Definition 3.5 and Conjecture 3.6]{BKS}.

For the second claim, \cite[Theorem 5.12 and Remark 5.2]{BKS}
give the element of \eqref{eq:RS} in the integral exterior bidual.
Concretely this is the lattice of $x\in\rwed_{\Q[G]}^r(\Q\otimes\mathcal U)$
such that every determinant of $r$ forms in
$\Hom_\Lambda(\mathcal U,\Lambda)$ takes $x$ into $\Lambda$.
Indeed the dual of the exterior power of the dual is described by
these tests since decomposable products generate the exterior power
and maps to $\Lambda$ kill $\Z$-torsion.

Let $\theta^{(r)}=e\theta^*_{S,T}$, now in $\R[G]$, and order
$\Sigma=\{v_1,\ldots,v_r\}$. The element is supported where
$h_\chi=r$. On this support $\alpha$ is an isomorphism rationally
on the place modules. Its determinant on the chosen differences is
one. Hence
\[
  (\rwed^r\alpha)(\rwed^r\lambda_S)(\eps^\Sigma)=\theta^{(r)} .
\]
This is the regulator $R_\eta$ of Rubin with
$\eta=w_{v_1}^*\wedge\cdots\wedge w_{v_r}^*$, using the negative
logarithm in the definitions on pp.~34 and 39 of \cite{Rub}.
The expansion in Lemma 2.2 on pp.~39--40 there uses positive
logarithms. For that expansion the element is $(-1)^r\eps^\Sigma$,
with the same integrality conclusion.
The support condition gives uniqueness since both maps are
isomorphisms on those top exterior lines. This proves B$'$.

For B, take any $y\in\rwed_\Lambda^r X_S$ and put
$m=(\rwed^r\alpha)y\in\Lambda$, using the integral projection.
On the same support, $y$ equals $m$ times the ordered product of
the chosen differences. Thus
$\theta^{(r)}y=(\rwed^r\lambda_S)(m\eps^\Sigma)$ in the real
exterior power. This proves the inclusion in B directly, in agreement
with \cite[Proposition 2.4]{Rub}. For $r=1$ one obtains Tate's
abelian rank-one assertion by fixing $S$ and taking all admissible
$T$, as required by \cite[Proposition 2.5]{Rub}.
\end{proof}

\subsection{Two further abelian consequences}

We specify the scope of two known implications of \eqref{eq:abelian}.
Let $K\subseteq M\subseteq L$, $H=\Gal(L/M)$, and retain the
torsion-free assumption on $U_{S,T}$ upstairs. It then holds in $M$
as well. Let $V\subseteq V'\subsetneq S$, of sizes $r,r'$, split
completely in $L$ and $M$ respectively. Use compatible choices of
places and order $V$ before $W=V'\setminus V$. Write $I(J)$ for
the augmentation ideal of $\Z[J]$ and put
$J_W=\prod_{v\in W} I(G_v)\Z[H]$ for the decomposition groups
$G_v\subseteq H$. Then
\begin{equation}\label{eq:mrs}
 \sum_{\sigma\in H}\sigma\eps^V_{L/K,S,T}\otimes\sigma^{-1}
   =(-1)^{r(r'-r)}\nu\bigl(\operatorname{Rec}_W
                    (\eps^{V'}_{M/K,S,T})\bigr)
\end{equation}
with second factor $\Z[H]/I(H)J_W$. Here $\operatorname{Rec}_W$
is the ordered contraction by local reciprocity. More precisely,
for $v\in W$ and $I_v'=I(G_v)\Z[G]$ the factor is
\[
 x\longmapsto
 \sum_{\tau\in G/H}\tau^{-1}(\operatorname{rec}_{w_v}(\tau x)-1)
 \quad\text{in } I_v'/I(H)I_v',
\]
where $w_v$ is restricted to $M$ and reciprocity refers to $L/M$.
The value is independent of the lifts of $\tau$ since $H$ acts
trivially on $M$ and the differences of the group-ring coefficients
belong to $I(H)\Z[G]$. We use the tensor identification of
\cite[(23)]{BKS} to put the resulting $J_W/I(H)J_W$ in the second
factor. The map $\nu$ is the integral injection immediately preceding
\cite[Conjecture 5.4]{BKS}.
Indeed \eqref{eq:abelian} is the hypothesis of
\cite[Theorem 5.16]{BKS}, which gives \eqref{eq:mrs}.

In particular take $M/K$ quadratic and $L=MD$ with $D/K$ finite
abelian and linearly disjoint from $M/K$. Take $V=\varnothing$
and let $W=V'$ be \emph{all} the places of $S$ split in $M$, still
with $r'<|S|$. Write $\tau$ for the involution fixing $D$ and
$\chi:\Z[G]\to\Z[H]$ for evaluation at $\tau=-1$.
With the choices and reciprocity convention of \cite[\S6.2]{BKS},
choose $u_i$ in the $(S,T)$-units of $M$ so that $u_i^{1-\tau}$
form a basis of the image under $1-\tau$, oriented by positive
determinant of the negative logarithms at the selected $w_j$ of $M$.
Applying \cite[Theorem 6.5]{BKS} to \eqref{eq:mrs} gives
the formula of \cite[Conjecture 6.3]{BKS},
\[
 \chi(\theta^{(0)})=
   2^{|S|-1-r'}\frac{h_{M,S,T}}{h_{K,S,T}}\,
   \det\bigl(\operatorname{rec}_{w_j}(u_i^{1-\tau})-1\bigr)_{i,j}
               \quad\text{in } J_W/I(H)J_W .
\]
Here $h_{M,S,T}$ and $h_{K,S,T}$ are the ray class numbers of the
respective $S$-integer rings. This is the stated refinement of Gross's
formula for tori in the quadratic setting of that theorem.

\section{Concluding remarks}

The two tests of \eqref{eq:reflection} use different information.
At zero the extra place changes a possible error while preserving
the arithmetic class. At one the test detects the only sign that
could fail to extend from the cyclic quotient to a signed group
element. Neither argument asks for a preferred representative in
integral $K_1$. This distinction also explains why the local
calculation \eqref{eq:factor} suffices for the finite-level
Rubin--Stark statement. Compatibility of choices of representatives
in an infinite tower is outside the scope of this argument.

\paragraph{Use of AI.}
OpenAI systems were used extensively in developing the arguments,
searching and comparing sources, checking calculations and drafting
the manuscript. The mathematical dependence on OpenAI's preprints is
specified separately in the text. No formal verification of this
manuscript is claimed.

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}